\documentclass[11pt]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\ketbra}[1]{#1#1^*}
\newcommand{\pos}[1]{[#1]_+}
\title{Sharp communication tails for exact qudit simulation}
\author{John Tripodo}
\date{18 December 2026 (v1); revised 19 December 2026 (v2)}
\begin{document}
\maketitle
\begin{abstract}
How rapidly can the communication tail decay in exact classical simulation of a qudit? For fixed dimension $d\ge4$, let $L$ be the finite message alphabet size specified by input-independent shared randomness. The optimal tail exponent is $1/(d-2)$: an exact protocol for all states and finite POVMs obeys $\Prb(L>x)\le C_d x^{-1/(d-2)}$, but every measurable exact protocol has $\E L^{1/(d-2)}=\infty$, already for pure states and binary rank-one tests. This exponent and the divergence of the critical moment were stated earlier by Nowicki and Eve \cite{Haeori}, answering the fixed-dimension question of Castellano, Sekatski and Brunner. We give a second proof. The converse uses Sobolev locality of fidelity averaging, along the same route as \cite{Haeori}; the construction is different and combines positive quadratic subdivision with sparse public hashing. Both parts of the theorem are also proved in Lean~4 by separate arguments \cite{Lean}.
\end{abstract}

\section{Model and result}
A sender given a density operator $\rho$ on $\mathbb C^d$ sends a classical message to a receiver given a finite positive operator-valued measure (POVM) $E=(E_a)_a$. The goal is to reproduce the Born probabilities $p_a(\rho,E)=\tr(\rho E_a)$ exactly for every input pair. The parties share a seed $\lambda$ independent of both inputs, with law $\mu$. The seed specifies a finite positive integer $L(\lambda)$. A randomized encoder $A_{\lambda i}(\rho)$ is a distribution on $1,\dots,L(\lambda)$, and a decoder $B_{\lambda i}(a\mid E)$ is a distribution on the outcomes of $E$; thus
\begin{equation}\label{eq:model}
 p_a(\rho,E)=\int \sum_{i=1}^{L(\lambda)} A_{\lambda i}(\rho)B_{\lambda i}(a\mid E)\,d\mu(\lambda).
\end{equation}
We assume joint measurability in seed and input (for measurements with each fixed finite number of outcomes), and measurability of $L$. Labels beyond $L$ can be assigned zero encoder weight. Private randomization can be incorporated into the public seed, with the other party ignoring that part. In particular the result has the same scope for deterministic encoders. The cost at fixed seed is $\log_2 L$ (or its ceiling for fixed-length binary messages). It is not the length of an input-dependent variable-length code.

\begin{theorem}[Sharp tail]\label{thm:main}
Fix an integer $d\ge4$ and write $\beta_d=1/(d-2)$.
\begin{enumerate}
\item There is a jointly measurable exact protocol of the form \eqref{eq:model} for all density operators and finite POVMs, with $\Prb(L>x)\le C_d x^{-\beta_d}$ for $x\ge1$.
\item Every jointly measurable exact protocol for pure preparations and binary tests $(\ketbra{y},I-\ketbra{y})$, where $y$ is a unit vector, satisfies $\E L^{\beta_d}=\infty$.
\end{enumerate}
Consequently the largest achievable tail exponent equals $\beta_d$, even for the restricted binary problem. At the endpoint the critical moment necessarily diverges.
\end{theorem}
The finite-alphabet obstruction in $d\ge4$ was established by de Gois, Santos and Vieira \cite{dGSV}. Castellano, Sekatski and Brunner \cite[Sec.~V]{CSB} proved an infinite-mean alphabet obstruction together with an achievable tail of exponent $1/(2d-2)$, and asked for the largest exponent $\beta$ such that $\Prb(\log_2 L>k)\le C_d2^{-\beta k}$. Their bounds were $1/(2d-2)\le\beta\le1$. A manuscript by Nowicki and Eve \cite[Cor.~8]{Xeolyxa} reports the achievable exponent $1/(d-1)$ using quadratic residuals, and the large-dimension estimates of \cite{Xyeorexa} leave the fixed-dimension exponent open. In a subsequent manuscript dated 17 December 2026 \cite{Haeori}, the same authors state, with proofs, the result of Theorem~\ref{thm:main}: the optimal public tail exponent $1/(d-2)$, attained in the tail sense, and divergence of the critical moment. They also give results on the mean alphabet cost, a trade-off between public and realized exponents, and Gaussian states. Their manuscript precedes this paper, and we claim no priority for Theorem~\ref{thm:main}. Version~1 of this paper did not cite it; this version corrects that omission.

For $d=2,3$, bounded-alphabet exact protocols are known \cite{RTQ,dGSV}; the theorem concerns the dimensions in which the alphabet must be unbounded.

To see why the endpoint matters, take $d=4$. A tail bounded by $C/\sqrt x$ is possible, but even a bound $C/(\sqrt x\log^2x)$ for all large $x$ would force $\E\sqrt L<\infty$. Thus a logarithmic improvement can already violate the converse.

The two powers in the proof have a geometric interpretation. The lower bound arises from the $d-2$ derivatives gained by orthogonality averaging. The upper bound uses mesh $h$ with omitted probability mass of order $h^2$; exceptional cells near a complex hyperplane number only $O_d(h^{-(2d-4)})$. Public hashing reduces the alphabet to that size without biasing the outcome probabilities.

\paragraph{Relation to \cite{Haeori}.} The converse in Section~\ref{sec:conv} follows the same route as \cite[Lemma~2]{Haeori}: averaging at fixed fidelity, the Jacobi multipliers of the averaging operator, Taylor coefficients at orthogonality that act as polynomials in the Laplacian, vanishing of weak derivatives on the zero set of the encoder, and dominated convergence at the critical moment. Here the uniform derivative bound \eqref{eq:derivbound} comes from an energy estimate for the differentiated Jacobi equation; \cite{Haeori} uses a Jacobi raising identity and Markov's polynomial inequality. The achievability proofs differ. Here a positive Bernstein refinement with guarded subdistributions (Section~\ref{sec:constr}) is compressed by an exact sparse public hash with a threshold set and a rejection step (Section~\ref{sec:hash}). In \cite{Haeori}, ray nets at dyadic scales, unbiased two-vertex estimates and a bin decoder that corrects collisions among exceptional center pairs play these roles. The Lean~4 project \cite{Lean} proves both parts of Theorem~\ref{thm:main} by further arguments. This paper does not treat the mean cost, the exponent trade-off or the Gaussian results of \cite{Haeori}.

\section{Converse: flatness at orthogonality}\label{sec:conv}
Let $X=\CP^{d-1}$ with invariant probability measure $\sigma$. For $0\le t\le1$, let $R_t B(x)$ be the average of $B(y)$ over rays with $\abs{x^*y}^2=t$, using unit representatives and the invariant conditional probability on that orbit. Such kernels can be realized by applying a Haar unitary to the fixed pair $(e_1,\sqrt t\,e_1+\sqrt{1-t}\,e_2)$. More precisely, the joint orbit law disintegrates over its first ray by averaging the second over the stabilizer of that ray. This specifies the averaging even at $t=0,1$, where an almost-everywhere conditional law alone would be insufficient. Both marginals are $\sigma$, so $R_t$ is an $L^2$ contraction by Jensen's inequality, and is positivity preserving.
\begin{lemma}[Flatness]\label{lem:flat}
If $A,B\ge0$ in $L^2(X,\sigma)$ and $\ip A{R_0B}=0$, then, with $q=(d-2)/2$,
\[
 0\le\ip A{R_tB}\le C_d\norm A_2\norm B_2 t^q\qquad(0<t\le1/2).
\]
Moreover $\ip A{R_tB}=o(t)$ as $t\downarrow0$ for every $d\ge4$.
\end{lemma}
\begin{proof}
We give the spectral argument, including the endpoint estimate. Lift functions on $X$ to phase-invariant functions on the real unit sphere $S^{2d-1}$. Its phase-invariant spherical harmonics have bidegree $(n,n)$; denote the corresponding orthogonal spaces by $\mathcal H_n$. Their orthogonal sum is dense in $L^2(X)$, by spherical harmonic decomposition (or the density of polynomials in the entries of $xx^*$). On $\mathcal H_n$ the spherical Laplacian has eigenvalue $-4n(n+d-1)$.

For completeness, the multiplier of $R_t$ can be read off without choosing a basis of harmonics. Average a harmonic about the stabilizer of the ray $x$. The result is a polynomial of degree at most $n$ in $t=\abs{x^*y}^2$, orthogonal to all lower-degree polynomials because spherical harmonics of distinct degrees are orthogonal. The squared overlap of a uniform ray with $x$ has density $(d-1)(1-t)^{d-2}$. The invariant polynomial is therefore proportional to the Jacobi polynomial $P_n^{(d-2,0)}(2t-1)$. Its value at $t=1$ is the original harmonic evaluated at $x$; the multiplier is
\begin{equation}\label{eq:mult}
 \phi_n(t)=\frac{P_n^{(d-2,0)}(2t-1)}{\binom{n+d-2}{n}},\qquad
 \phi_n(0)=\frac{(-1)^n}{\binom{n+d-2}{n}}.
\end{equation}

\paragraph{Endpoint derivatives and a uniform bound.}
Put $s=d-2$ and $\Lambda_n=n(n+d-1)$. The Jacobi differential equation in the variable $t$ is
\[
 t(1-t)\phi_n''+(1-dt)\phi_n'+\Lambda_n\phi_n=0.
\]
Equating Taylor coefficients at zero gives directly
\begin{equation}\label{eq:ratio}
 \frac{\phi_n^{(j)}(0)}{\phi_n(0)}
 =\frac{1}{j!}\prod_{k=0}^{j-1}\bigl[-\Lambda_n+k(k+d-1)\bigr].
\end{equation}
Thus the ratio is a degree-$j$ polynomial in the Laplacian eigenvalue. In particular $\abs{\phi_n^{(j)}(0)}\le C_{d,j}(1+n)^{2j-s}$ by \eqref{eq:mult}. We claim the same bound uniformly on the half interval:
\begin{equation}\label{eq:derivbound}
 \sup_{0\le t\le1/2}\abs{\phi_n^{(j)}(t)}\le C'_{d,j}(1+n)^{2j-s}.
\end{equation}
For $n<j$ the derivative is zero, and for $n=j$ it is constant. Otherwise differentiating the differential equation $j$ times shows that $g=\phi_n^{(j)}$ satisfies
\[
 t(1-t)g''+(1+j-(d+2j)t)g'+\ell g=0,
 \qquad\ell=(n-j)(n+j+d-1)>0.
\]
Set $u(\theta)=g((1-\cos\theta)/2)$, $0\le\theta\le\pi/2$. Then
\[
 u''+c(\theta)u'+\ell u=0,\quad
 c(\theta)=(j+1/2)\cot(\theta/2)-(s+j+1/2)\tan(\theta/2).
\]
In particular $c\ge-(s+j+1/2)$. The energy $F=u^2+(u')^2/\ell$ satisfies
$F'=-2c(u')^2/\ell\le2(s+j+1/2)F$. Integrating from a positive angle and letting it tend to zero (where $u'(0)=0$) gives
\[
 \abs{u(\theta)}\le e^{(s+j+1/2)\pi/2}\abs{u(0)}.
\]
This proves \eqref{eq:derivbound}. Only the Jacobi equation and endpoint values are needed \cite{DLMF}.

\paragraph{Locality.}
By \eqref{eq:ratio}, the operator $D_j$ with multipliers $\phi_n^{(j)}(0)$ equals $p_j(\Delta)R_0$ for a polynomial $p_j$ of degree $j$. By \eqref{eq:mult}, $R_0B$ belongs to $H^s(S^{2d-1})$: in the spectral characterization of this Sobolev space the weight $(1+4n(n+d-1))^s$ is canceled by $\abs{\phi_n(0)}^2=O_d((1+n)^{-2s})$.

Positivity implies $R_0B=0$ almost everywhere on the set where $A>0$. A Sobolev function has zero weak gradient almost everywhere on any of its constant level sets (the usual Sobolev locality lemma, e.g. \cite[Lemma 7.7]{GT}). In a chart, if $\partial^\alpha R_0B$ vanishes almost everywhere on this set and $\abs\alpha<s$, it lies locally in $H^1$. Its zero set contains the original set up to a null set, so the same assertion holds for each next derivative. Induction to order $s$ and a countable atlas give the claim. In particular
\begin{equation}\label{eq:local}
 \ip A{D_j B}=0\qquad(2j\le s).
\end{equation}
This statement is about weak derivatives on the zero set, not pointwise smoothness of the encoder or decoder.

\paragraph{Uniform remainder.}
Set $J=\lceil s/2\rceil-1$, so $2J<s\le2(J+1)$. Subtract the Taylor polynomial of $\phi_n$ of order $J$ at zero. For $n\le t^{-1/2}$, \eqref{eq:derivbound} bounds the remainder by
\[
 C_d t^{J+1}(1+n)^{2(J+1)-s}\le C'_d t^{s/2}.
\]
For $n>t^{-1/2}$, apply \eqref{eq:derivbound} to $\phi_n(t)$ and each Taylor monomial:
$t^j(1+n)^{2j-s}\le t^{s/2}$ for $0\le j\le J$.
Thus the remainder has $L^2$ operator norm $O_d(t^{s/2})$. Together with \eqref{eq:local} this proves the bound.

For $d>4$ it already gives $o(t)$. For $d=4$, the difference quotient $(R_t-R_0)/t$ is uniformly bounded on $L^2$ by \eqref{eq:derivbound} with $j=1$; its multipliers converge individually to those of $D_1$. Dominated convergence of the squared coefficients in the orthogonal expansion gives strong convergence on $L^2$. Equation \eqref{eq:local} with $j=1$ now gives the required $o(t)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, part 2]
Apply the binary protocol at fidelity $t$. For a seed with $L$ messages write $a_\lambda(t)=\sum_{i=1}^L\ip {A_{\lambda i}}{R_t B_{\lambda i}}$, with $B_i$ the probability of the rank-one outcome. Exactness and Tonelli's theorem give
\[
 \int a_\lambda(t)\,d\mu(\lambda)=t.
\]
At $t=0$ all terms are nonnegative, so outside one null set every term of the finite sum has zero orthogonality average. Moreover $0\le A_i,B_i\le1$ and $\sum_i A_i=1$, whence
\[
 \sum_i\norm {A_i}_2\norm {B_i}_2
 \le\left(\sum_i\norm {A_i}_2^2\sum_i\norm {B_i}_2^2\right)^{1/2}\le\sqrt L.
\]
Lemma~\ref{lem:flat} implies $a_\lambda(t)/t\to0$ for almost every seed. It also gives
\[
 \frac{a_\lambda(t)}{t}\le\min(t^{-1},C_d\sqrt L\,t^{q-1})
 \le C'_d L^{1/(2q)}.
\]
For $q=1$ the second bound is immediate; for $q>1$ it follows by balancing the two terms (or bounding their minimum by their weighted geometric mean). If $\E L^{1/(2q)}<\infty$, dominated convergence makes the expectation of $a_\lambda(t)/t$ tend to zero, contradicting its exact value one. Since $2q=d-2$, the critical moment diverges.
\end{proof}

\section{Construction: positive quadratic refinement}\label{sec:constr}
We first construct a positive mixture of finite control distributions, then compress the fine levels. All constants in this section depend only on $d$, never on the input or the number of outcomes.

\paragraph{Reducing the receiver's POVM.}
A finite POVM can be spectrally refined into positive multiples $\tau_a y_a y_a^*$ of rank-one projectors, with $\sum_a\tau_a=d$ and $0<\tau_a\le1$. Bob can randomize it further so that at most $d^2$ nonzero terms remain. Indeed, if there are more than $d^2$, a real dependence $\sum_a c_a y_a y_a^*=0$ exists, with both signs since taking traces gives $\sum_a c_a=0$. Move the weights in the direction $c$ to the first zero weight, and in direction $-c$ to the first zero weight. A mixture of the two endpoint weight vectors has the original vector as its mean. Repeat until at most $d^2$ terms survive, keeping the original outcome labels for postprocessing. This preserves every Born probability in expectation. For measurability, stratify by ordered eigenvalue multiplicities. On each stratum the spectral projections are polynomials in the matrix with coefficients depending continuously on the distinct eigenvalues. Apply Gram--Schmidt to the projected coordinate basis, skipping zero residuals in order. Select a dependence by row reduction with first available pivots and first free variable set to one, all other free variables zero. Each step uses Borel operations, including the minimum ratios giving the two endpoints. The support decreases at each step, so the recursion is finite for each outcome count. These choices are independent of Alice's state and of the hash.

\paragraph{Coordinates and control weights.}
Choose the first coordinate of maximum modulus of the input ray and divide by it. After permuting coordinates this represents the ray by $v(z)=(1,z)$, with $z\in\mathbb C^{d-1}$ in the real box $[-1,1]^m$, $m=2d-2$. Partition each chart into fixed coarse cubes of side $h_0$ (dyadic, chosen small below). Subdivide each cube into dyadic children of side $h_r=2^{-r}h_0$. Use deterministic tie-breaking at boundaries. For a cube of side $h$ the real quadratic
$f_E(z)=v(z)^*Ev(z)$ has exact coefficients $b_i(E)$ in the tensor-product Bernstein basis $B_i(z)$ of degree two in each coordinate, $i\in\{0,1,2\}^m$. With $z_i$ the associated Greville node (coordinates at endpoints or midpoints),
\begin{equation}\label{eq:bern}
 b_i(E)=f_E(z_i)-\frac{h^2}{8}\sum_{\ell:i_\ell=1}\partial_\ell^2 f_E .
\end{equation}
This follows by checking monomials $1,z_\ell,z_\ell^2,z_\ell z_k$, or the three univariate Bernstein coefficients of a quadratic and tensoring. Write
\[
 n_i=b_i(I),\quad p_i(E)=b_i(E)/n_i,\quad
 \lambda_i(z)=B_i(z)n_i/\norm{v(z)}^2 .
\]
Equation \eqref{eq:bern} implies $n_i\ge 1-mh^2/4\ge 1/2$ for small $h_0$. Thus $\lambda_i(z)$ are nonnegative and sum to one. The Born probability is exactly $\sum_i\lambda_i(z)p_i(E)$, even though the individual controls $p_i(E)$ may be negative.

A single dyadic subdivision maps parent coefficients to child coefficients by the tensor product $W'$ of the univariate row-stochastic matrices
\[
 \begin{pmatrix}1&0&0\\1/2&1/2&0\\1/4&1/2&1/4\end{pmatrix},
 \qquad
 \begin{pmatrix}1/4&1/2&1/4\\0&1/2&1/2\\0&0&1\end{pmatrix}.
\]
These follow by substituting the left or right half-interval variables into the Bernstein basis. With $n'=W'n$, let $W_{ij}=W'_{ij}n_j/n'_i$. Then $W$ is row-stochastic, $p_{\rm child}=Wp_{\rm parent}$, and for every input $z$ in the child,
\begin{equation}\label{eq:compat}
 \lambda_{\rm parent}(z)=\lambda_{\rm child}(z)W .
\end{equation}
The last identity follows by evaluating the subdivision relation for an arbitrary parent coefficient vector, then multiplying by the normalization weights. It is the compatibility required for telescoping the successive distributions.

\paragraph{Control bounds.}
For a rank-one effect $E=\tau yy^*$ write $P(z)=f_E(z)/\norm{v(z)}^2$. By \eqref{eq:bern}, uniformly on the bounded charts,
\[
 \abs{p_i(E)-P(z_i)}\le C_d\tau h^2,\qquad
 p_i(E)\ge-C_d\tau h^2.
\]
Indeed each second derivative in \eqref{eq:bern} is bounded by a constant times $\tau$, while $n_i$ differs from $\norm{v(z_i)}^2$ by $O_d(h^2)$ and is bounded below. Also $\sqrt{P(z)}=\sqrt\tau\,\abs{y^*v(z)}/\norm{v(z)}$ is $C_d\sqrt\tau$-Lipschitz. Consequently if $P_* = \max_{z\in Q}P(z)$ on a parent cube $Q$, every control obeys
\begin{equation}\label{eq:variation}
 \abs{p_i(E)-P_*}\le C_d\bigl(h\sqrt{\tau P_*}+\tau h^2\bigr).
\end{equation}
Choose a constant $K$ large enough so that whenever $\max_i p_i(E)>K\tau h^2$, every $p_i(E)\ge K\tau h^2/2$. To see this explicitly, put $u=\sqrt{P_*/\tau}/h$. From $p_i\le P_*+C_d\tau h^2$ we have $u^2>K-C_d$. The relative error in \eqref{eq:variation} is at most $C_d(u^{-1}+u^{-2})$, so for sufficiently large $K$ it is at most $1/4$, and the ratio of smallest to largest control is at least $3/5$. This also covers effects with zeros in the cube; no division by a zero probability is needed.

\paragraph{Guarded subdistributions.}
Fix the chosen coarse cube and Bob's reduced POVM. At its center choose the first reference outcome $a_0$ with Born probability at least $1/d^2$. Choose $h_0$ small enough, depending on $d$ and $K$, that all its coarse controls obey $p_i(E_{a_0})\ge 1/(2d^2)$, by the uniform control and Lipschitz estimates. At level $r$ put
\[
 g_r(a)=K\tau_a h_r^2,\quad
 w_r=1-2Kd h_r^2,\quad
 U_i^{(r)}(a)=\pos{p_i(E_a)-g_r(a)}\quad(a\ne a_0).
\]
Define a vector of mass $w_r$ by
\[
 V_i^{(r)}(a)=U_i^{(r)}(a)\ (a\ne a_0),\qquad
 V_i^{(r)}(a_0)=w_r-\sum_{a\ne a_0}U_i^{(r)}(a).
\]
Because $\sum_a p_i(E_a)=1$ and $U_i^{(0)}(a)\le p_i(E_a)+C_d\tau_a h_0^2$, the reference component at level zero is nonnegative if $h_0$ is chosen smaller once more. We also take $w_0>0$.

For a child and its parent, we claim
\begin{equation}\label{eq:guard}
 0\le U^{(r)}(a)-WU^{(r-1)}(a)\le g_{r-1}(a)-g_r(a)\qquad(a\ne a_0)
\end{equation}
componentwise. If no parent control exceeds $g_{r-1}$ the left inequality is immediate. Otherwise every parent control is at least $g_{r-1}/2$, by the choice of $K$. Hence $U^{(r-1)}\le p_{\rm parent}-g_{r-1}/2$, so $WU^{(r-1)}\le p_{\rm child}-2g_r\le U^{(r)}$. For the right inequality, convexity of the positive part gives $WU^{(r-1)}\ge\pos{p_{\rm child}-g_{r-1}}$; the positive part is 1-Lipschitz. This proves \eqref{eq:guard}. The total increase of the nonreference components is at most $3Kd h_r^2$, while $w_r-w_{r-1}=6Kd h_r^2$. The reference increment is therefore also nonnegative, and all $V_i^{(r)}$ are nonnegative by induction.

\paragraph{An exact mixture.}
Choose level $0$ with probability $w_0$ and $r\ge1$ with probability $w_r-w_{r-1}$, using shared randomness independent of inputs. If Alice selects a control label $i$ with weights $\lambda_i(z)$, the base decoder is $V_i^{(0)}/w_0$. At a finer level it is
\begin{equation}\label{eq:level}
 q_i(a)=\frac{V_i^{(r)}(a)-(WV^{(r-1)})_i(a)}{w_r-w_{r-1}}.
\end{equation}
It is a probability vector by \eqref{eq:guard} and the mass identity. Equation \eqref{eq:compat} telescopes the weighted expectation through level $r$ to $\sum_i\lambda_i(z)V_i^{(r)}(a)$. Nonreference components differ from $p_i(E_a)$ by at most $O_d(\tau_a h_r^2)$; the reference difference is bounded by the sum of these errors and $1-w_r$. Hence this cumulative distribution converges to the Born distribution. This proves exactness if all control labels are sent. We now reduce the alphabet.

\section{Compression by sparse public hashing}\label{sec:hash}
At a fine level, \eqref{eq:guard} and \eqref{eq:level} imply
\begin{equation}\label{eq:baseline}
 0\le q_i(a)\le b_a:=\frac{\tau_a}{2d}\qquad(a\ne a_0).
\end{equation}
If all parent controls for outcome $a$ are at least $g_{r-1}(a)$, then all child controls are also at least $g_{r-1}(a)$, and the increment in \eqref{eq:guard} is exactly $g_{r-1}-g_r$. In particular $q_i(a)=b_a$.

\begin{lemma}[Sparse exceptions]\label{lem:sparse}
For each outcome $a\ne a_0$, at level $r\ge1$ the number of fine control labels in a fixed coarse cube with $q_i(a)\ne b_a$ is at most $C_d h_r^{-(2d-4)}$, uniformly in the rank-one direction.
\end{lemma}
\begin{proof}
An exceptional label must lie in a parent cube with some control below its guard. At its Greville node the bound on $p_i-P(z_i)$ gives $P(z_i)\le C_d\tau_a h_r^2$. Since the chart is bounded, this means
$\abs{\overline{y_0}+\tilde y^*z_i}\le C_d h_r$ for $y=(y_0,\tilde y)$.
If $\norm{\tilde y}$ is sufficiently small (a constant depending only on $d$), the affine expression is uniformly bounded away from zero on the chart, so reducing the initial mesh if needed excludes this case. Otherwise some complex coordinate of $\tilde y$ has modulus bounded below by a positive constant depending only on $d$. Within any fixed choice of parent grid intervals for the other $m-2$ real coordinates, this chosen complex coordinate must lie within $O_d(h_r)$ of a specified point: the other coordinates vary by only $O_d(h_r)$. Thus only $O_d(1)$ pairs of its real grid intervals can qualify. There are $O_d(h_r^{-(m-2)})$ choices of the other intervals; the fixed number of children and controls per parent changes only the constant. Since $m-2=2d-4$, the result follows.
\end{proof}

\begin{lemma}[Exact sparse hashing]\label{lem:hash}
Let $I$ be a finite label set and suppose a decoder has a reference outcome $a_0$ and, for each $a\ne a_0$, $0\le q_i(a)\le b_a$, with $q_i(a)=b_a$ for all but at most $S$ labels $i$ for each such $a$, where $S$ is a nonnegative integer. If $\sum_{a\ne a_0}2b_a\le1$, the decoder can be simulated exactly, in expectation over an input-independent shared hash, from an alphabet of size $H=3\max(1,S)$. The sender need not know the decoder.
\end{lemma}
\begin{proof}
Choose a uniformly random map $F:I\to[H]$ (independent values for different labels) and send $F(i)$. The receiver proposes $a\ne a_0$ with probability $2b_a$, placing the remaining proposal probability on $a_0$. For a proposed $a$ with $b_a>0$, draw $u\in[0,1]$ uniformly and define
\[
 T=\{j:1-q_j(a)/b_a>u\}.
\]
This set has at most $S$ members. Condition on the proposed outcome and threshold, chosen independently of $F$. If $F(i)\in F(T)$, return the reference outcome. Otherwise emit $a$ with probability $[2(1-1/H)^{\abs T}]^{-1}$ and return the reference on rejection. The acceptance probability is legal since $(1-1/H)^{\abs T}\ge1-\abs T/H\ge2/3$. For $i\in T$ acceptance is impossible. For $i\notin T$, independence gives collision-free probability $(1-1/H)^{\abs T}$, so conditional acceptance averaged over $F$ equals $1/2$. Averaging over $u$, which excludes $i$ from $T$ with probability $q_i(a)/b_a$, and over the proposal gives exactly $q_i(a)$. Normalization handles the reference outcome. A zero $b_a$ needs no proposal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, part 1]
Apply Lemma~\ref{lem:hash} at each fine level, with $S=\lceil C_d h_r^{-(2d-4)}\rceil$ from Lemma~\ref{lem:sparse}. Here $\sum_{a\ne a_0}2b_a\le\sum_a\tau_a/d=1$. Alice sends the chart and coarse-cube key together with the hash value. Use one public table indexed by pairs of keys and fine labels, with independent uniform entries in $[H]$. Bob forms $T$ only within the received key. Thus the bound on $S$ applies to that set even if the exceptional labels change with the measurement or the key. Bob's POVM reduction, reference choice, proposal and threshold do not depend on the hash. Alice's choice of control is also independent of it. Thus the conditional averaging in Lemma~\ref{lem:hash} is applicable for every input. At level zero send the finite label directly. For each level use a fixed upper bound on $S$ valid for all decoders, including those obtained by different random refinements. The shared randomness may be realized by a countable choice of level, a uniform table on its finite label set and independent uniform variables for sampling. Every lookup, comparison and finite cumulative sampling operation is Borel. In particular the alphabet does not depend on the number of POVM outcomes. Mixed state inputs are handled by a measurable sampling of a pure state from a spectral ensemble. All of these auxiliary random draws can be public with unused parts ignored, so the only communicated label belongs to a seed-specified alphabet.

The alphabet is bounded by $C_d h_r^{-(2d-4)}$ at level $r$, and the probability of levels above $r$ is $1-w_r=2Kd h_r^2$. Taking the largest $r$ for which the increasing bound $C_d h_r^{-(2d-4)}$ is at most $x$ (and enlarging the constant for small $x$) gives
\[
 \Prb(L>x)\le C'_d x^{-2/(2d-4)}=C'_d x^{-1/(d-2)}.
\]
The moment conclusion in part 2 rules out any tail with exponent strictly larger, by the layer-cake formula for $\E L^{\beta_d}$. This completes the theorem.
\end{proof}

\section{Scope and consequences}
The tail statement concerns the size of the alphabet available at each public seed. It permits unbounded shared randomness and computation, including a fully random hash of a finite universe at each chosen level. It does not optimize expected bits, finite worst-case approximate communication, or the memory needed for repeated measurements. As an immediate consequence, the achievable protocol has finite $\E L^a$ for $0<a<1/(d-2)$, but no exact protocol has finite critical moment. Thus the exponent is attained in the tail sense, not in the moment sense.

In dimension four the exponents from \cite{CSB}, \cite{Xeolyxa} and Theorem~\ref{thm:main} (stated earlier in \cite{Haeori}) are respectively $1/6$, $1/3$ and $1/2$. In dimension five they are $1/8$, $1/4$ and $1/3$. The upper construction applies to arbitrary finite POVMs, and the converse needs only rank-one binary tests. The dimension dependence of constants and the minimum expected number of bits are separate questions; \cite{Haeori} treats the mean alphabet cost.

\paragraph{Research assistance.} AI systems contributed substantially to the arguments, manuscript, computational tests and Lean formalization. The companion Lean project \cite{Lean} proves both parts of Theorem~\ref{thm:main}. It uses angular differences for locality and a measurable Gram decomposition with a distributed reserve for the simulation. These arguments give a separate proof of the result.

\paragraph{Version history.} Version~1 (18 December 2026) did not cite \cite{Haeori}, which had appeared on 17 December 2026 and states the same theorem. Version~2 cites it, states that the theorem appeared there first, compares the two proofs at the end of Section~1, and cites the Lean project. The mathematics of Sections~2--4 is unchanged.

\end{document}